\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,graphicx,booktabs,xcolor,hyperref}
\definecolor{link}{RGB}{0,0,145}
\hypersetup{hypertexnames=false,unicode=true,colorlinks=true,allcolors=link,
 pdfauthor={Zhongshu Li},pdftitle={Moll's Arctangent Sequence at Split Primes},
 pdfsubject={Number theory},pdflang={en},bookmarksopen=true,bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\let\basecite\cite
\renewcommand{\cite}[1]{\unskip\nobreak\hspace{.06em}\textsuperscript{\normalfont\scriptsize\basecite{#1}}}
\begin{document}
\pdfbookmark[0]{Moll's Arctangent Sequence at Split Primes}{title}
\begin{center}
\vspace*{6pt}
{\fontsize{18}{22}\selectfont Moll's Arctangent Sequence at Split Primes\par}
\vspace{10pt}
{\large\hypersetup{urlcolor=black}\href{https://orcid.org/0009-0000-8241-0182}{Zhongshu Li}\par}
\vspace{2pt}
{\large\hypersetup{urlcolor=black}\href{https://www.goldbach.tech/}{Our Goldbach Community}\par}
\end{center}

\begin{abstract}
Moll asked for an exact formula for the exponent of \(13\) in the real part of \(\prod_{k=1}^n(1+ik)\). We give one for every prime \(p\equiv1\pmod4\). Two sums of floors determine the answer unless they agree. In that case we compute the missing digits by truncated products in residue classes. Moll's approximation to the valuation at index \(n+267\) is exact for the last time at \(n=227981\). We also prove a statistical form of Moll's slope conjecture. For each fixed positive tolerance, the valuation divided by \(n\) differs from \(1/(p-1)\) by at least that tolerance at only \(O((\log N)^2)\) indices up to \(N\). A spacing argument also bounds the mean absolute error of the unnormalized valuations by \(O((\log N)^2)\). We determine the equality cases in a bound for common prime divisors, disprove the prime selection rule of Amdeberhan, Medina and Moll at \(n=4755\), and describe the four branches of the factorially normalized sequence. The proofs are formalized in Lean~4.
\end{abstract}

\section{Introduction}

The two square roots of \(-1\) modulo \(13\) are \(5\) and \(8\). Among the integers from \(1\) to \(108\), each of these residue classes occurs eight times. Each root lifts to a class modulo \(13^2\) that occurs once, and neither lift occurs modulo \(13^3\). The two counts, with multiplicity, are therefore both \(9\). Yet the real part of
\[
 (1+i)(1+2i)\cdots(1+108i)
\]
is divisible by \(13^{11}\) and no higher power of \(13\). Where do the two extra factors come from, and how large can such discrepancies be?

Write
\begin{equation}\label{eq:def}
 W_n=X_n+iY_n=\prod_{k=1}^n(1+ik),\qquad
 f_n=(-1)^{n+1}X_n,\qquad \omega_n=|W_n|^2=\prod_{k=1}^n(k^2+1).
\end{equation}
We take \(W_0=1\). The tangent of \(\sum_{k=1}^n\arctan k\) is \(Y_n/X_n\).
Amdeberhan, Medina and Moll\cite{AMM} conjectured that this tangent is never an integer for \(n\ge5\). Moll\cite{Moll} studied the signed real coordinate \(f_n\) as a way to detect prime divisors of the denominator. His experiments with \(13\) led to accurate approximations. On p.~5 and again at the end of Section~8 he left open the problem of an exact formula for \(v_{13}(f_n)\). We use the numbering and wording of his 2012 manuscript throughout.

Write \(v_p\) for the valuation on nonzero \(p\)-adic integers, normalized by \(v_p(p)=1\). We call \(p\) \emph{split} if \(p\equiv1\pmod4\). Put
\[
 w_n=v_p(f_n),\qquad J_n=\lfloor\log_p(n^2+1)\rfloor .
\]
For a split prime, one can count powers dividing the norm by lifting the two roots of \(-1\). Amdeberhan, Medina and Moll\cite{AMM} give the asymptotic \(v_p(\omega_n)\sim 2n/(p-1)\) in Theorem~6.5. Their method for first-order recurrences\cite{roots} gives \(n/(p-1)+O(\log n)\) for each root separately. The difficulty for \(w_n\) is that taking the real part adds two products. Their orders may coincide, as in the example above.

Theorem~\ref{th:exact} gives a finite formula for \(w_n\). In a tie, each additional digit requires just \(J_n+1\) layers of residue classes per root. The formula involves no earlier term of the sequence. Our second result controls how often the extra divisibility can affect the slope. Theorem~\ref{th:mean} bounds its cumulative effect.

\begin{theorem}\label{th:main}
For every split prime \(p\) and all integers \(K,N\ge1\),
\begin{equation}\label{eq:stat}
 \#\left\{1\le n<N:\left|\frac{w_n}{n}-\frac1{p-1}\right|\ge\frac1K\right\}
 \le 2K(J_N+1)(\lfloor\log_2 N\rfloor+1).
\end{equation}
In particular \(w_n/n\) converges in natural density to \(1/(p-1)\), and
\(\liminf_{n\to\infty}w_n/n=1/(p-1)\).
\end{theorem}

Moll's Conjecture~5.5 predicts this slope for the primes he calls type~2. Bala\cite{Bala} proposed that the odd primes of this type are exactly the split primes. Cerd\'a Bennassar\cite{Cer} emphasized the necessary exception at \(2\) and left the split asymptotic open. Theorem~\ref{th:main} allows an infinite exceptional set. The question of ordinary convergence remains.

The distinction between a coordinate and the full product also matters for three other questions. Both roots must occur early for a large prime to divide consecutive terms. This gives a sharp refinement of Moll's Note~4.8 and exposes a failure of the rule in Conjecture~7.15 of Amdeberhan, Medina and Moll.\cite{AMM} Over the reals, keeping the phase of the product explains the four branches in Moll's Problem~3.4. The integrality conjecture concerns a different issue. Ono\cite{Ono} and Correia\cite{Cor} obtained sparsity estimates for integral tangents. Our exceptional set concerns the size of a valuation at one fixed prime.

\section{Two counts and a cancellation term}

First, \(X_n\ne0\). Indeed, the product of any four successive factors of \(W_n\) is \(2\bmod 4\) in \(\mathbb Z[i]\), since modulo \(4\) they give the factors for \(1,2,3,4\) in some order. Starting with \((W_0,W_1,W_2,W_3)=(1,1+i,-1+3i,-10)\), induction gives
\begin{equation}\label{eq:two}
 v_2(X_n)=\lfloor(n+1)/4\rfloor,\qquad 2^{\lfloor(n+1)/4\rfloor}\mid Y_n .
\end{equation}
This is the order in Moll's Theorem~5.1.\cite{Moll} In particular \(w_n\) is defined, and the norm in \eqref{eq:def} gives
\[
 w_n\le M_n:=\left\lfloor\tfrac n2\log_p(n^2+1)\right\rfloor .
\]

Fix a split prime \(p\). Choose \(a_1^2\equiv-1\pmod p\), and, for \(t\ge1\), take the least nonnegative residue
\begin{equation}\label{eq:lift}
 a_{t+1}\equiv a_t\left(1+\frac{p+1}2(a_t^2+1)\right)\pmod {p^{t+1}} .
\end{equation}
If \(p^t\mid a_t^2+1\), squaring shows that the new error is congruent to \(-p(a_t^2+1)\) modulo \(p^{t+1}\). The lifts are compatible and give a root \(\rho\in\mathbb Z_p\). We use either \(\alpha=\rho\) or \(\alpha=-\rho\). Put \(J=J_n\), and set
\[
 C_r(a)=\left\lfloor\frac{n-a}{p^r}\right\rfloor-
         \left\lfloor\frac{-a}{p^r}\right\rfloor,\qquad
 V_\alpha=\sum_{r=1}^J C_r(a),\quad a\equiv\alpha\pmod{p^{J+1}} .
\]
Here \(a\) is any integer representative. Write \(V_n=\min(V_\rho,V_{-\rho})\).

\begin{lemma}\label{lem:split}
For \(P_n(\alpha)=\prod_{k=1}^n(k-\alpha)\) we have
\[
 X_n+\alpha Y_n=\alpha^n P_n(\alpha),\qquad v_p(P_n(\alpha))=V_\alpha .
\]
In particular \(p^r\) divides both \(X_n\) and \(Y_n\) if and only if \(r\le V_n\). Moreover,
\begin{equation}\label{eq:floor}
 \left|V_\alpha-\frac{n}{p-1}\right|\le J+1 .
\end{equation}
\end{lemma}
\begin{proof}
Evaluate \eqref{eq:def} at \(i=\alpha\) and use \(1+k\alpha=\alpha(k-\alpha)\).
The \(r\)-th count is the number of \(1\le k\le n\) congruent to \(\alpha\bmod p^r\). Such a \(k\) has \(p^r\mid k^2+1\), so the counts vanish beyond \(J\). Summing them gives the order. The two evaluations recover the coordinates since \(2\alpha\) is a unit. Finally each count differs from \(n/p^r\) by at most one. The omitted geometric tail \(n/(p^J(p-1))\) is at most one, since \(p^{J+1}>n^2+1\ge2n\).
\end{proof}

Let \(U_{\alpha,s}\) denote the residue of \(p^{-V_\alpha}P_n(\alpha)\) modulo \(p^s\). For the moment these are units defined by a product of length \(n\). Proposition~\ref{pr:block} below replaces that product by a bounded number of blocks per level.

\begin{theorem}[Exact split valuation]\label{th:exact}
If \(V_\rho\ne V_{-\rho}\), then \(w_n=V_n\). If they agree, then
\begin{equation}\label{eq:exact}
 w_n=V_n+\sum_{s=1}^{M_n-V_n}
 \mathbf 1\bigl\{U_{\rho,s}+(-1)^n U_{-\rho,s}\equiv0\pmod{p^s}\bigr\}.
\end{equation}
The sum stops at the first failed test. For \(p=13\) take \(a_1=5\).
\end{theorem}
\begin{proof}
Adding the two evaluations gives
\[
 2X_n=\rho^n\bigl(P_n(\rho)+(-1)^n P_n(-\rho)\bigr).
\]
Unequal orders give the smaller order. Otherwise, divide by \(p^{V_n}\) and count the successive powers dividing the sum of the two units. The bound \(w_n\le M_n\) terminates the count.
\end{proof}

\subsection*{Computing a digit without a product of length \(n\)}
Products with the multiples of \(p\) removed are classical in the theory of the \(p\)-adic gamma function\cite{Dwork} and in congruences for factorial quotients.\cite{Gran} Here the endpoints may have either sign and depend on the required precision.

For \(j,L\ge0\) let \(E_j(L)\) be the \(j\)-th elementary symmetric sum of \(0,\ldots,L-1\), with \(E_0(L)=1\). Define
\[
 B_s(u,L)=\sum_{j=0}^{\min(s-1,L)}p^j E_j(L)u^{L-j}.
\]
The binomial expansion
\begin{equation}\label{eq:newton}
 E_j(L)=\sum_{i=0}^{2j}e_{j,i}\binom Li,\qquad
 e_{j+1,i+1}=i(e_{j,i}+e_{j,i-1})
\end{equation}
uses \(e_{0,0}=1\), \(e_{j+1,0}=0\), and zero entries outside the stated range.
Indeed, adjoining \(L\) gives \(E_{j+1}(L+1)-E_{j+1}(L)=L E_j(L)\). Apply Pascal's identity and \(L\binom Li=i\binom Li+(i+1)\binom L{i+1}\) to obtain \eqref{eq:newton} by induction. This is also the associated Stirling recurrence of the first kind, with \(e_{j,i}=d(i,i-j)\) in Morrow's notation\cite{Mor} for \(i\ge j\).

\begin{proposition}\label{pr:block}
For \(s\ge1\), choose \(a=\pm a_{J+s}\) using the same choice of sign as in \(\alpha=\pm\rho\). For \(0\le r\le J\), put
\[
 \ell_r=\lfloor-a/p^r\rfloor,\qquad u_r=\lfloor(n-a)/p^r\rfloor.
\]
For each \(1\le b<p\), put
\[
 m_{rb}=\left\lfloor\frac{\ell_r-b}{p}\right\rfloor,\qquad
 L_{rb}=\left\lfloor\frac{u_r-b}{p}\right\rfloor-m_{rb}.
\]
Then
\begin{equation}\label{eq:blocks}
 U_{\alpha,s}\equiv\prod_{r=0}^J\prod_{b=1}^{p-1}
 B_s\bigl(b+p(m_{rb}+1),L_{rb}\bigr)\pmod{p^s}.
\end{equation}
\end{proposition}
\begin{proof}
For a factor of order \(r\), replacing \(\alpha\) by \(a\) preserves its order and changes the quotient after division by \(p^r\) by a multiple of \(p^s\). The resulting quotients are precisely the integers in \((\ell_r,u_r]\) prime to \(p\). Indeed, to a quotient \(t\) corresponds \(k=a+p^rt\). Those congruent to \(b\) form an arithmetic progression of length \(L_{rb}\) starting at \(b+p(m_{rb}+1)\). Expand its product \(\prod_{j=0}^{L-1}(u+pj)\) and discard all powers of \(p\) of degree at least \(s\). This gives \(B_s(u,L)\).
\end{proof}

Thus each unit uses \((p-1)(J+1)\) blocks at precision \(s\), with the same coefficients \eqref{eq:newton} for every block. The count is per digit, with no assertion that the total number of digits is small. In the opening example the lifts start with \(5,70,239,239,143044,1999509\). At precision \(s=3\), \eqref{eq:blocks} gives \(768\) and \(753\) modulo \(2197\). Their sum is \(9\cdot13^2\), accounting for the two extra powers.

\subsection*{The last agreement with the empirical formula}

Moll tested a four-level approximation over \(200\,000\) indices. It was accurate on most of that interval. How far can exact agreement persist? For \(n\ge0\), write
\[
 \delta(n)=\mathbf1\{n\bmod2197>1690\},\qquad
 h_6(n)=19+\sum_{j=1}^4\left\lceil \frac n{13^j}\right\rceil+\delta(n).
\]
This is (8.22) in the author's version.\cite{Moll} Applying the correction (8.21) directly to (8.20) gives a slightly different expression,
\[
 g(n)=h_6(n)+\mathbf1\{2197\mid n\},
\]
because \(1+\lfloor n/2197\rfloor\) replaces \(\lceil n/2197\rceil\). We treat both conventions.

\begin{proposition}\label{pr:last}
For \(p=13\) and all integers \(n\ge0\),
\[
 w_{n+267}\ \ge\ g(n)+\left\lfloor\frac{n+143311}{371293}\right\rfloor .
\]
For each of \(g\) and \(h_6\), the last agreement with \(w_{n+267}\) is at \(n=227981\).
\end{proposition}
\begin{proof}
For \(j=1,\ldots,5\), the larger of the two positive root representatives modulo \(13^j\) is respectively
\[
 8,\quad 99,\quad 1958,\quad 28322,\quad 228249 .
\]
Using the larger root at each level gives a lower bound for either branch count through \(n+267\). These five lower bounds are
\[
 20+\left\lceil\frac n{13}\right\rceil,\quad
 1+\left\lceil\frac n{169}\right\rceil,\quad
 \left\lfloor\frac{n+506}{2197}\right\rfloor,\quad
 \left\lfloor\frac{n+506}{28561}\right\rfloor,\quad
 \left\lfloor\frac{n+143311}{371293}\right\rfloor .
\]
The third is \(\lfloor n/2197\rfloor+\delta(n)\), and the fourth is at least \(\lceil n/28561\rceil-1\). Thus the first four sum to at least \(g(n)\). The fifth is positive from \(n=227982\) onwards. At \(n=227981\), the two full counts at index \(228248\) are \(19022\) and \(19017\) by \eqref{eq:lift}. The smaller is \(g(n)=h_6(n)\), so Theorem~\ref{th:exact} gives equality.
\end{proof}

\section{Spacing of large cancellations}

Put \(c=1/(p-1)\). A large value of \(w_n-V_n\) means that the real coordinate is much more divisible than the two coordinates together. If this happens again soon afterwards, the intervening product must account for the extra divisibility.

\begin{lemma}\label{lem:gap}
Write \(W_{n+h}/W_n=A+iD\), with \(h\ge1\). If \(D\ne0\), then
\begin{equation}\label{eq:min}
 \min(w_n,w_{n+h})=\min\{w_n,V_n+v_p(D)\}.
\end{equation}
The sequence \(V_n\) is nondecreasing. If \(2h\le n\) and \(n+h\le N\), then \(D\ne0\) and
\begin{equation}\label{eq:short}
 2v_p(D)\le h(J_N+1).
\end{equation}
\end{lemma}
\begin{proof}
The common power of \(p\) dividing \(X_n,Y_n\) persists under multiplication in \(\mathbb Z[i]\). This proves monotonicity by Lemma~\ref{lem:split}. For \(r\le w_n\), the identity \(X_{n+h}=A X_n-DY_n\) gives
\[
 p^r\mid X_{n+h}\quad\Longleftrightarrow\quad p^r\mid DY_n
 \quad\Longleftrightarrow\quad r\le V_n+v_p(D).
\]
For the last equivalence, if \(r>v_p(D)\), test both coordinates at \(r-v_p(D)\). This argument also covers \(Y_n=0\).

To see why \(D\) cannot vanish in a short interval, remove the quarter turns and write
\[
 \prod_{j=1}^t(n+j-i)=a_t'-ib_t'\qquad(0\le t\le h).
\]
We claim \(a_t'>0\), \(0\le nb_t'\le2t a_t'\), with \(b_t'>0\) for \(t>0\). Initially the pair is \((1,0)\). At the next step it changes from \((a,b)\) to \((xa-b,a+xb)\), where \(x=n+t+1\). Since \(b\le a\), both new entries are positive, and
\[
 n(a+xb)+2(t+1)b\le (n+2tx+2(t+1))a\le2(t+1)xa .
\]
Thus multiplication by \(i^h\) restores a nonzero imaginary part. Finally
\(p^{2v_p(D)}\le D^2\le(N^2+1)^h\), proving \eqref{eq:short}.
\end{proof}

\begin{corollary}\label{cor:adj}
For \(n\ge0\),
\[
 \min(w_n,w_{n+1})=\min\{w_n,V_n+v_p(n+1)\},
 \qquad
 \left|\min(w_n,w_{n+1})-(n+1)c\right|\le2J_n+2 .
\]
In particular \(\liminf w_n/n=c\).
\end{corollary}
\begin{proof}
Take \(h=1\), so \(D=n+1\). The minimum is at least \(V_n\), and \(v_p(n+1)\le J_n\) since \(n+1\le n^2+1\) for integer \(n\ge0\). Use \eqref{eq:floor}. Thus every sufficiently late pair has an entry with normalized value arbitrarily close to \(c\), and \(w_n\ge V_n\ge cn-J_n-1\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Call an index in the set on the left of \eqref{eq:stat} exceptional. Set \(L=J_N+1\) and \(B=2KL\). We claim that any two exceptional indices \(n<m\) satisfy
\begin{equation}\label{eq:separation}
 n\le B(m-n).
\end{equation}
Suppose instead that \(h=m-n\) satisfies \(Bh<n\). Then \(2h\le n\) and, for \(t=n,m\), we have \(t/K>2hL\). By \eqref{eq:floor}, \(w_t\ge V_t\ge ct-L\), so the deviation must be positive. It follows that
\[
 w_t\ge ct+t/K > V_t+(2h-1)L\ge V_t+hL.
\]
Since \(V_m\ge V_n\), both orders exceed \(V_n+hL\), contradicting Lemma~\ref{lem:gap}.

For \(2^j\le n<2^{j+1}\) assign to \(n\) the integer \(\lfloor Bn/2^j\rfloor\). Two exceptional indices in this interval cannot receive the same integer, since that would give \(B(m-n)<2^j\le n\). All labels lie between \(B\) and \(2B-1\), giving \eqref{eq:stat} after summation over \(j\). For any fixed tolerance choose \(K\) with reciprocal below it and divide by \(N\).
\end{proof}

The same spacing argument also controls the unnormalized excess. For integers \(H\ge1\),
\begin{equation}\label{eq:tail}
 \#\{0\le n<N:w_n>V_n+H(J_N+1)\}
 \le 2H+\lfloor N/H\rfloor+1 .
\end{equation}
Indeed, after discarding \(n<2H\), any two such indices have distance greater than \(H\) by Lemma~\ref{lem:gap}. This gives \eqref{eq:tail} by grouping the remaining indices according to \(\lfloor n/H\rfloor\).

A thin exceptional set could still contribute substantially to the average. We now bound its contribution without assigning the worst-case order to every exceptional index.

\begin{theorem}\label{th:mean}
For every split prime and integer \(N\ge1\),
\[
 \sum_{n=0}^{N-1}\left|w_n-\frac n{p-1}\right|
 \le 2N(J_N+1)(\lfloor\log_2 N\rfloor+2).
\]
\end{theorem}
\begin{proof}
Use the same \(L=J_N+1\), and set \(e_n=w_n-V_n\) for \(0\le n<N\), with \(e_n=0\) thereafter. We claim
\begin{equation}\label{eq:excess}
 \min(e_n,e_m)\le (m-n)L \qquad (0\le n<m).
\end{equation}
It suffices to take \(m<N\). If \(2(m-n)\le n\), Lemma~\ref{lem:gap} and \(V_m\ge V_n\) give the claim. Otherwise the norm bound \(e_n\le w_n\le nL/2\) suffices.

In any interval of \(2^k\) consecutive indices we can retain one index \(b\) such that the sum over the interval is at most \(e_b+k2^k L\). This is clear for \(k=0\). Combine two intervals of length \(2^k\), retaining the larger of their two surviving values. By \eqref{eq:excess} the discarded one costs at most \(2^{k+1}L\), exactly the extra allowance at level \(k+1\).

Take \(k=1+\lfloor\log_2 N\rfloor\) and the interval starting at zero. Since \(N\le2^k\le2N\) and \(e_b\le NL\), the total excess is at most \(NL+2kNL\). The sum of the errors in \eqref{eq:floor} contributes at most another \(NL\).
\end{proof}

\section{When both roots occur}

Before the index reaches \(p\), a split prime can divide \(\omega_n\) at most twice. Each root contributes once, as observed by Amdeberhan, Medina and Moll\cite{AMM} on p.~1844 after (7.30). This gives both an extremal result for common divisors and a counterexample to a conjecture about \(\omega_n\).

\subsection*{The largest common prime}

Let \(G_n=\gcd(f_{n-1},f_n)\) for \(n\ge1\), and let \(P(G_n)\) be its largest prime divisor, with \(P(1)=1\). Moll's Note~4.8\cite{Moll} suggests \(P(G_n)\le 2n\). The repeated-prime argument of Cilleruelo\cite{Cil} already gives the underlying obstruction for the norm. See also Ono's Lemma~2.2\cite{Ono} and Correia's divisibility bound for the common factor of the two coordinates.\cite{Cor} The distance between the two roots supplies the following refinement.

\begin{theorem}\label{th:common}
For \(n\ge4\),
\[
 P(G_n)\le 2n-\frac{3+\sqrt{8n-23}}2.
\]
Equality holds precisely when \(2n=d^2+d+6\) for some positive odd integer \(d\) such that \(d^2+4\) is prime. In that case \(P(G_n)=d^2+4\).
\end{theorem}
\begin{proof}
The displayed bound is strictly greater than \(n\), since
\((2n-3)^2-(8n-23)=4(n^2-5n+8)>0\). Take a prime \(p>n\).
The recurrence \(X_n=X_{n-1}-nY_{n-1}\) shows that \(p\mid G_n\) if and only if both coordinates of \(W_{n-1}\) vanish modulo \(p\). This requires \(p\mid\omega_{n-1}\), hence \(p\) splits. Evaluating at the two roots as in Lemma~\ref{lem:split}, we get the criterion
\begin{equation}\label{eq:pair}
 p\mid G_n\quad\Longleftrightarrow\quad
 \exists\,1\le k<j<n:\quad j+k=p,\qquad p\mid j^2+1 .
\end{equation}
Indeed \(k\equiv-j\pmod p\) is the other root and both representatives lie below \(p\).

Write \(d=j-k\). Then \(0<d\le 2n-2-p\), and \(p\mid d^2+4\) because \(d\equiv2j\pmod p\). Consequently
\[
 p\le d^2+4\le(2n-2-p)^2+4 .
\]
Equivalently, \((4n-3-2p)^2\ge8n-23\), and \(4n-3-2p>0\). This proves the bound. Equality forces \(p=d^2+4\) and \(d=2n-2-p\), with \(d\) odd. Conversely, under the stated conditions \(p=d^2+4>n\). Take \(j=n-1=(p+d)/2\) and \(k=(p-d)/2\). Then \(4(j^2+1)\equiv0\pmod p\), so \eqref{eq:pair} gives equality.
\end{proof}

For example \(d=3\) gives \(P(G_9)=13\). The equality criterion makes no assumption about the infinitude of primes of the form \(d^2+4\).

\subsection*{A prime selected too early}

Amdeberhan, Medina and Moll\cite{AMM} proposed a specific way to exhibit a prime occurring exactly once in \(\omega_n\). Let \(q_k\) be the \(k\)-th prime congruent to \(1\bmod4\), starting with \(q_1=5\), and let
\[
 y(k)=\lfloor\sqrt5\,\gamma k\log k\rfloor,
 \qquad y(k)\le n<y(k+1),
\]
where \(\gamma\) is Euler's constant. Their formula (7.38) uses \(e=v_{q_k}(\omega_{y(k)})\) to choose a prime. For \(e=1,0,2\), it defines \(\Phi(n)\) as the order of \(\omega_n\) at \(q_k,q_{k-1},q_{k+1}\), respectively. Conjecture~7.15 predicts \(\Phi(n)=1\) for every \(n\ge4\).

\begin{proposition}\label{pr:choice}
Conjecture~7.15 of Amdeberhan, Medina and Moll is false. In its first case, \(\Phi(4755)=2\).
\end{proposition}
\begin{proof}
We have \(q_{579}=9413\), \(y(579)=4753\), and \(y(580)=4763\). The two identities
\[
 4658^2+1=2305\cdot9413,\qquad
 4755^2+1=2402\cdot9413
\]
exhibit the two roots. Below \(9413\) each occurs just once and contributes exactly one factor. Thus the order is one at the left endpoint and two at \(4755\), before the prime can change.

Here are details to reproduce the three numerical inputs. The prime count below \(9413\) is
\[
 \sum_{\substack{2\le m<9413\\m\equiv1\pmod4}}
 \mathbf1\{\gcd(m,\min(97,m-1)!)=1\}=578 .
\]
Trial division through \(97\) also proves that \(9413\) is prime. This suffices since \(98^2>9413\).
For \(H_t=\sum_{j=1}^t1/j\), use
\[
 H_t-\log t-\frac1{2t}\le\gamma\le H_t-\log t-\frac1{2t+1}.
\]
Indeed the left side increases and the right side decreases to \(\gamma\), by the midpoint and trapezoidal bounds for the integral of \(1/x\) from \(t\) to \(t+1\).
At \(t=128\), \(5.433147092<H_t<5.433147093\) by rational addition. Using \(0.693147180<\log2<0.693147181\) gives \(0.57721<\gamma<0.577226\). To reproduce the logarithms, use
\[
 \left|\tfrac12\log\frac{1+x}{1-x}-
 \sum_{j=0}^{r-1}\frac{x^{2j+1}}{2j+1}\right|
 \le\frac{x^{2r+1}}{1-x^2}\qquad(0<x<1)
\]
from the geometric series. Take \(x=1/3,\ r=11\) for \(\log2\), then \(x=(k-512)/(k+512),\ r=3\) for \(\log k-9\log2\). This gives
\[
 6.36130<\log579<6.36131,\qquad 6.36302<\log580<6.36303.
\]
Together with \(2.23606<\sqrt5<2.23607\), the bounds give the two claimed floors.
\end{proof}

Cilleruelo\cite{Cil} proved that \(\omega_n\) is never a square for \(n\ge4\). The counterexample concerns the proposed choice of a witness. It uses the rule exactly where the prime at the left endpoint has the desired order.

\section{Four branches after factorial normalization}

To see the four branches of the real coordinate, keep the argument of \(W_n\) as well as its magnitude. Put
\[
 Q_n=f_n/n!,\qquad C=\sqrt{\sinh\pi/\pi},\qquad
 R_n=\prod_{k=1}^n\sqrt{1+k^{-2}},\qquad
 S_n=\sum_{k=1}^n\arctan(1/k).
\]
Moll's Theorem~3.1\cite{Moll} gives the bound with \(C\) and lists it as best possible, although the proof explicitly leaves optimality open. His Problem~3.4 asks why coloring \(Q_n\) by \(n\bmod4\) separates the plotted branches. The phase and radius already appear in Sections~7.3 and~7.5 of Amdeberhan, Medina and Moll.\cite{AMM} Ono\cite{Ono} records the stronger phase estimate \(S_n=\log n+c_0+O(1/n)\). For the joint limit we need only that \(S_n\) increases without bound and \(S_{n+1}-S_n\to0\).

\begin{theorem}\label{th:branch}
Fix integers \(a\ge0\) and \(d\ge1\). Along \(n=a+dm\), the set of coordinatewise subsequential limits of \((Q_{n+h})_{h\ge0}\) is exactly
\begin{equation}\label{eq:curves}
 \left\{\bigl(C\cos(\theta+h\pi/2)\bigr)_{h\ge0}:
                    0\le\theta\le2\pi\right\}.
\end{equation}
In particular \(Q_n\) has limit set \([-C,C]\) on every such progression, although \(|Q_n|<C\) at every finite index. For each fixed \(h\ge0\), the difference \(Q_{n+h}-Q_n\) has limit set
\[
 [-2C|\sin(h\pi/4)|,\,2C|\sin(h\pi/4)|].
\]
It tends to zero exactly when \(4\mid h\).
\end{theorem}
\begin{proof}
Since \(\arctan k=\pi/2-\arctan(1/k)\), the sign in \(f_n\) gives
\[
 Q_n=R_n\cos(S_n+n\pi/2+\pi).
\]
Euler's sine product at \(i\) yields \(R_n^2\uparrow\sinh\pi/\pi\), with strict increase. The sequence \(S_n\) increases without bound by comparison with the harmonic series, and \(0\le S_{n+h}-S_n\le h/(n+1)\).

From any sequence of indices tending to infinity we may extract a subsequence along which the angle modulo \(2\pi\) converges on the circle. For every fixed \(h\) the additional angle tends to \(h\pi/2\). This proves the inclusion in \eqref{eq:curves}, with a common subsequence for all coordinates.

Conversely take \(n=a+4dm\), so the quarter turn is fixed modulo \(2\pi\). For each sufficiently large integer \(j\) choose the first \(m\) for which
\(S_{a+4dm}\ge\theta-a\pi/2-\pi+2\pi j\).
The overshoot tends to zero, since consecutive increments on this progression do. The selected indices are eventually strictly increasing and realize the requested profile. Projection onto the first coordinate gives the full interval and proves optimality. Subtracting that coordinate from the \(h\)-th gives the stated interval by the cosine difference identity. If it degenerates to a point, boundedness implies convergence.
\end{proof}

Thus four is the least positive step preserving a branch asymptotically. A step of three cycles through all four quarter turns. A multiple of four simply refines the original coloring.

\clearpage
\section*{Formal proof index}
\addcontentsline{toc}{section}{Formal proof index}
The \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/tree/8b765f09f63683b7df5be5a0a99188159c68dbc9}{Lean sources} use finite lifts and congruences throughout. In particular, the integer in \texttt{common\_residual} represents all the unit tests up to the cutoff. The finite bound uses \(1\le n<N\). The density proof also allows index zero, which changes the count by at most one. The selector is refuted with its interval index explicit. Links use the original Goldbach proofs where available and the accompanying repository for the extensions. The \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Audit.lean\#L3-L170}{axiom audit} checks the public theorems.

\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Statement & Lean proofs\\
\midrule
\eqref{eq:def} & Coordinates & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/5ca7674fe0135e2fb453e02ac36bed5202491dc3/lean/Conjectures/PaperProblems/MollValuation.lean\#L21-L55}{product}, \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Results.lean\#L15-L25}{alignment}\\
\eqref{eq:two} & Nonvanishing & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/5ca7674fe0135e2fb453e02ac36bed5202491dc3/lean/Conjectures/PaperProblems/MollValuation.lean\#L70-L130}{order at two}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/5ca7674fe0135e2fb453e02ac36bed5202491dc3/lean/Conjectures/PaperProblems/MollValuation.lean\#L280-L289}{cutoff}\\
\eqref{eq:lift} & Compatible lifts & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/5ca7674fe0135e2fb453e02ac36bed5202491dc3/lean/Conjectures/PaperProblems/MollValuation.lean\#L250-L277}{lifts}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/5ca7674fe0135e2fb453e02ac36bed5202491dc3/lean/Conjectures/PaperProblems/MollValuation.lean\#L294-L359}{splitting}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/5ca7674fe0135e2fb453e02ac36bed5202491dc3/lean/Conjectures/PaperProblems/MollValuation.lean\#L409-L423}{compatibility}\\
\ref{lem:split} & Counts and content & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/5ca7674fe0135e2fb453e02ac36bed5202491dc3/lean/Conjectures/PaperProblems/MollValuation.lean\#L176-L234}{counts}, \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Adjacent.lean\#L64-L107}{content}, \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Adjacent.lean\#L163-L211}{error}\\
\ref{th:exact} & Valuation formula & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/5ca7674fe0135e2fb453e02ac36bed5202491dc3/lean/Conjectures/PaperProblems/MollValuation.lean\#L479-L545}{initial formula}, \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Adaptive.lean\#L77-L146}{digit tests}\\
\eqref{eq:newton} & Newton coefficients & \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Blocks.lean\#L20-L100}{coefficients}, \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Blocks.lean\#L103-L153}{blocks}\\
\ref{pr:block} & Unit products & \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Strips.lean\#L33-L100}{one layer}, \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Strips.lean\#L102-L150}{iteration}, \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Adaptive.lean\#L13-L65}{precision}\\
\(n{=}108\) & The example at 108 & \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Results.lean\#L27-L58}{calculation}\\
\ref{pr:last} & Last exact match & \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Approximation.lean\#L14-L26}{formulas}, \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Approximation.lean\#L28-L96}{loss}, \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Approximation.lean\#L98-L124}{endpoint}\\
\ref{lem:gap} & Short products & \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Gap.lean\#L6-L87}{sector}, \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Spacing.lean\#L13-L51}{orders}\\
\ref{cor:adj} & Adjacent orders & \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Adjacent.lean\#L110-L136}{identity}, \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Adjacent.lean\#L215-L243}{estimate}, \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Adjacent.lean\#L270-L320}{limits}\\
\ref{th:main} & Exceptional set & \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Thin.lean\#L11-L59}{packing}, \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Thin.lean\#L61-L117}{bound}, \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Thin.lean\#L127-L134}{limit}\\
\eqref{eq:tail} & Excess above the base & \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Spacing.lean\#L53-L106}{spacing}, \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Thin.lean\#L119-L125}{tail}, \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Density.lean\#L16-L110}{density}\\
\ref{th:mean} & Total absolute error & \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Mean.lean\#L14-L50}{binary sum}, \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Mean.lean\#L52-L100}{excess}, \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Mean.lean\#L102-L121}{error}\\
\eqref{eq:pair} & Two roots & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4a4bf0bdccb4c8a4fc4b9e335c117a608380c2f2/lean/Conjectures/PaperProblems/MollCommonPrimes.lean\#L152-L250}{root criterion}\\
\ref{th:common} & Extremal prime & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4a4bf0bdccb4c8a4fc4b9e335c117a608380c2f2/lean/Conjectures/PaperProblems/MollCommonPrimes.lean\#L260-L310}{bound}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4a4bf0bdccb4c8a4fc4b9e335c117a608380c2f2/lean/Conjectures/PaperProblems/MollCommonPrimes.lean\#L354-L440}{equality}\\
\ref{pr:choice} & Cutoffs and prime rank & \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Index.lean\#L21-L145}{cutoffs}, \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Selector.lean\#L20-L66}{prime count}\\
\ref{pr:choice} & Failure at 4755 & \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Selector.lean\#L69-L138}{orders}, \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Selector.lean\#L142-L164}{selector}, \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Results.lean\#L64-L66}{disproof}\\
\ref{th:branch} & Sharp constant & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/847fc67425b8c6b86d682d687e95af0106f7f401/lean/Conjectures/PaperProblems/MollFactorialLimits.lean\#L151-L244}{polar form}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/847fc67425b8c6b86d682d687e95af0106f7f401/lean/Conjectures/PaperProblems/MollFactorialLimits.lean\#L347-L415}{sharpness}\\
\ref{th:branch} & Joint limit profiles & \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Branches.lean\#L19-L181}{profiles}, \href{https://github.com/CARL-JOSEPH-LEE/moll-arctangent-sums/blob/8b765f09f63683b7df5be5a0a99188159c68dbc9/Paper/Branches.lean\#L183-L251}{differences}\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Acknowledgments.}
The author thanks \href{https://www.goldbach.tech/}{Our Goldbach Community} for maintaining the problem collection and proof verification infrastructure, and the Lean and Mathlib contributors for the libraries used here. Moll's numerical examples and Bala's distinction between split and inert primes helped shape the questions.

\paragraph{Use of AI.}
OpenAI Codex carried out most of the mathematical exploration, Lean formalization, drafting and revision. Additional AI agents reviewed the arguments and exposition. The author checked and understood parts of the work. Formal verification covers the stated mathematical propositions and cannot establish historical priority.

\end{document}